\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D50}
\definecolor{accent}{HTML}{08675F}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,
  pdftitle={Bent Boolean functions at the linear gate threshold},
  pdfauthor={Daniel Cahill},pdfsubject={Boolean circuit complexity},
  pdfkeywords={bent functions, binary gates, circuit size, Walsh transform}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\cc}{\operatorname{CC}}
\newcommand{\W}{\mathcal W}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\heading}[1]{\par\medskip\noindent{\large\bfseries\color{ink}#1}\par\nobreak\smallskip}
\newcommand{\step}[1]{\par\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsf{doi:\,#1}}}
\title{Bent Boolean functions at the linear gate threshold}
\author{Daniel Cahill}
\date{21 December 2026}
\begin{document}

\begin{center}
  {\LARGE\bfseries\color{ink}Bent Boolean functions\\[3pt]
   at the linear gate threshold\par}
  \vspace{7pt}
  {\large Daniel Cahill}\quad\textcolor{accent}{\textbar}\quad 21 December 2026
\end{center}
\smallskip
\begin{quotation}\small
\noindent\textbf{Abstract.}
We classify the bent Boolean functions on \(n\) inputs computable with at most
\(n\) gates over the full binary basis, with free constants, complementation
and fanout. They are exactly the quadratics whose interaction graph is
a perfect matching or a four-vertex path together with a perfect matching
on the remaining vertices. Their minimum sizes are \(n-1\) and \(n\),
respectively. The proof removes disjoint quadratic terms and uses the
Walsh supports of two restrictions to identify the remaining four-variable
function. We count the labelled functions and give examples for which
Walsh magnitudes and many coordinate-face weights fail to determine
whether the gate bound holds.
\end{quotation}

\heading{1\quad The question and the classification}
A circuit that depends on all \(n\) inputs needs at least \(n-1\) binary
gates. For bent functions, what does one more gate permit? We show that
its only possible effect on the quadratic interaction graph, beyond the
minimum-size case, is to join two matching edges into a path.

All arithmetic on bits is over \(\F\). A circuit is an acyclic network with
one output. Each gate computes an arbitrary Boolean function of two bits
and costs one, including an XOR gate. Constants, copying a signal and
complementing any wire or the output are free. Let \(\cc(f)\) be the minimum
gate count. Input coordinates are fixed throughout.

For \(f\colon\F^n\to\F\) define
\[
  \W_f(u)=\sum_{x\in\F^n}(-1)^{f(x)+u\cdot x}.
\]
The function is \emph{bent} if \(|\W_f(u)|=2^{n/2}\) at every \(u\). This
requires even \(n\). For a quadratic \(f\), its \emph{interaction graph}
has vertices \(1,\ldots,n\) and an edge \(ij\) for each term \(x_i x_j\)
in the unique multilinear polynomial for \(f\).

\begin{theorem}\label{main}
Let \(f\) be bent on \(n\ge 2\) inputs. Then \(\cc(f)\le n\) if and only
if \(f\) is quadratic and its interaction graph has one of the following
forms, with arbitrary affine terms allowed.
\begin{enumerate}
\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
\item A perfect matching. In this case \(\cc(f)=n-1\).
\item A path \(P_4\) on four vertices and a perfect matching on the remaining
vertices. In this case \(\cc(f)=n\).
\end{enumerate}
\end{theorem}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{tabular}{@{}c@{\hspace{35pt}}c@{}}
\begin{picture}(145,13)
\color{ink}\linethickness{1.1pt}
\multiput(5,6)(57,0){3}{\line(1,0){21}}
\multiput(5,6)(57,0){3}{\circle*{5}}
\multiput(26,6)(57,0){3}{\circle*{5}}
\end{picture}&
\begin{picture}(145,13)
\color{ink}\linethickness{1.1pt}
\put(5,6){\line(1,0){21}}\put(47,6){\line(1,0){21}}\put(111,6){\line(1,0){21}}
{\color{accent}\linethickness{2pt}\put(26,6){\line(1,0){21}}}
\multiput(5,6)(21,0){4}{\circle*{5}}
\multiput(111,6)(21,0){2}{\circle*{5}}
\end{picture}\\[-1pt]
\small \(ab+cd+ef\)\enspace (five gates)&
\small \(ab+bc+cd+ef\)\enspace (six gates)
\end{tabular}
\end{center}
{\small\textbf{2020 Mathematics Subject Classification.} 68Q06, 06E30.\quad
}

\newpage
\heading{2\quad Walsh identities and gate elimination}
For background on bent functions see Rothaus~\cite{rothaus} and
Carlet~\cite[Chapter~6]{carlet}. We give the identities used below.
By expanding the square and using character orthogonality,
\[
 C_f(d):=\sum_x(-1)^{f(x)+f(x+d)}
     =2^{-n}\sum_u\W_f(u)^2(-1)^{u\cdot d}.
\]
Thus \(f\) is bent exactly when \(C_f(d)=0\) for every \(d\ne0\),
since \(C_f(0)=2^n\). In particular all \(n\) variables are essential.

\step{Pinning one input.}
Write \(f_b\) for the function obtained by setting \(s=b\). For each
frequency \(u\) on the other \(n-1\) inputs we have
\[
 \W_f(0,u)=\W_{f_0}(u)+\W_{f_1}(u),\qquad
 \W_f(1,u)=\W_{f_0}(u)-\W_{f_1}(u).
\]
For bent \(f\), exactly one of \(\W_{f_0}(u),\W_{f_1}(u)\) is nonzero,
and its magnitude is \(2^{n/2}\). The two supports partition \(\F^{n-1}\).
Parseval's identity on \(n-1\) bits gives
\begin{equation}\label{size}
  2^n |\supp\W_{f_b}|=\sum_u\W_{f_b}(u)^2=2^{2(n-1)},
  \qquad |\supp\W_{f_b}|=2^{n-2}.
\end{equation}
Exactly one support contains \(u=0\), so the other restriction is
balanced, taking each value equally often. It depends on every
remaining input. Indeed, ignoring one input confines the support to the
\(2^{n-2}\) frequencies zero in its coordinate, and balance excludes the
zero frequency as well, contradicting~\eqref{size}. For \(n\ge4\) neither
restriction is constant, since a constant has support of size one.

\step{Gate types.}
After eliminating constants and unary operations, each essential binary
gate is XOR or AND up to input and output complements. A truth table of
weight one or three gives the AND type. Of the tables of weight two,
only XOR and its complement depend on both inputs.

\begin{lemma}\label{root}
A bent function on \(n\ge4\) inputs cannot have the form \(G(t,H(z))\),
where \(t\) is a single input, \(H\) is independent of \(t\), and \(G\)
is a binary gate.
\end{lemma}
\begin{proof}
Both arguments of \(G\) are essential. An XOR-type gate makes a flip
of \(t\) flip the output everywhere, giving autocorrelation \(-2^n\).
An AND-type gate makes one restriction at \(t\) constant.
\end{proof}

\begin{lemma}\label{pair}
Suppose \(n\ge4\) and a minimum circuit for a bent \(f\) uses two distinct
inputs \(a,b\) only at the same gate \(g\). Then \(f=g(a,b)+h(z)\),
where \(g\) has quadratic term \(ab\), \(h\) is bent on the other inputs
and \(\cc(h)=\cc(f)-2\).
\end{lemma}
\begin{proof}
Absorb wire complements into the gate tables. Write \(f=H(g(a,b),z)\).
XOR type is impossible since flipping both bits would preserve \(f\).
For AND type, any nonzero shift of the pair changes \(g\) at exactly two
of the four points. For fixed \(z\), the contribution to autocorrelation
is \(4\) if \(H(\cdot,z)\) is constant and zero otherwise. The total is
zero, so every such unary function is nonconstant. Consequently
\(H(t,z)=t+h(z)\). The Walsh transform factors, and \(|\W_g|=2\) gives
bentness of \(h\).

Fixing the pair gives \(h\) up to a free complement. Since \(f\) also
uses the other inputs, \(g\) has a successor. Fixing the pair removes
\(g\) and reduces that successor to a free unary operation or a constant.
Thus \(\cc(h)\le\cc(f)-2\).
Computing \(g\) and adding its output to \(h\) gives the reverse inequality.
\end{proof}

\newpage
\heading{3\quad Necessity in Theorem~\ref{main}}

\step{The single repeated input.}
Retain just the gates feeding the output in a minimum circuit of size
\(g\le n\). A gate taking the same signal twice, even with different
complements, reduces to a free operation. The \(g\) gates receive \(2g\)
wires in total. Every input and every nonoutput gate has at least one
outgoing wire. Counting wire incidences gives
\[
  \sum_{v\ne\mathrm{output}}(\operatorname{outdeg}(v)-1)
        = 2g-(n+g-1)=g-n+1.
\]
It follows that \(g=n-1\) or \(g=n\). We induct on even \(n\), keeping
track of which equality holds. For \(n=2\), an affine function has a
constant derivative in every direction. All other functions have the
form \(ab\) plus an affine term and are bent, since each nonzero shift
changes exactly two values. Each costs one gate.

Call two inputs as in Lemma~\ref{pair} a \emph{private pair}. Removing
such a pair subtracts two from both \(g\) and \(n\). Induction applies to
the remaining bent function, and restoring the pair adds one isolated
edge. When \(g=n-1\), every nonoutput vertex has outdegree one. The
circuit is a tree and a gate farthest from the output has a private pair.

It remains to consider \(g=n\) with no private pair. Exactly one vertex
has outdegree two. If it were a gate, its incoming subcircuit would be a
tree containing a private pair. Hence some input \(s\) occurs twice.
Separate its occurrences into two leaves of a tree. Every subtree
containing neither occurrence is a single leaf, since otherwise it has
a private pair. If both occurrences lay below the same child of the
root, the other child would be a private input, contrary to
Lemma~\ref{root}. Each branch therefore starts at \(s\) and successively
combines its current value with single, previously unused inputs.
Denote the two sets of private inputs by \(X,Y\).

\step{The root is of XOR type.}
For AND type we may complement the output and absorb signs into the
branches. If either private set is empty, the corresponding branch is a
literal of \(s\) and one restriction is constant. Otherwise pin \(s\)
to the value giving a balanced restriction. The fractions of ones in
the two restricted branches multiply to \(1/2\), since the private
sets are disjoint. These fractions are dyadic. If both were strictly
between zero and one, their product in lowest terms would have
denominator at least four. Thus one branch is identically one. This
contradicts the fact that the balanced restriction uses every remaining
input.

We may now write \(f=A(s,X)+B(s,Y)\). If one private set is empty,
adding its literal of \(s\) just shifts the Walsh spectrum of the other
branch up to sign. That branch would be bent on \(n\) inputs, despite
having a private input at its last gate. Lemma~\ref{root} excludes this.
Thus both sets are nonempty.

\step{The supports force four inputs.}
For \(b\in\F\) the identity
\(\W_{f_b}(u,v)=\W_{A_b}(u)\W_{B_b}(v)\)
gives two nonempty rectangles partitioning the frequency grid.
After interchanging the branches if needed, both rectangles span the
entire \(Y\)-frequency set. Indeed, if one rectangle misses a row, the
other contains that whole row and hence every column. Disjointness
forces the first rectangle to fill its own rows. If neither misses a
row, interchange rows and columns.

For each \(b\), fix \(u\) with \(\W_{A_b}(u)\ne0\). Then
\(|\W_{B_b}(v)|\) is constant in \(v\), and Parseval gives the value
\(2^{|Y|/2}\). Thus \(B_b\) is bent. Its last gate has a private input
if \(|Y|\ge 2\). By Lemma~\ref{root} and evenness, \(|Y|=2\).
Consequently the two spectra of \(A_b\) have complementary supports
with nonzero magnitude \(2^{n/2-1}\). Their sum and difference show
that \(A\) is bent on \(n-2\) inputs. Its last gate also has a private
input, so \(|X|=1\) and \(n=4\).

\newpage
\heading{4\quad The path, the converse and the count}

\step{Identifying the path.}
Write \(X=\{x\}\), \(Y=\{y,z\}\), ordering \(y,z\) so the first gate in
\(B\) is \(q(s,y)\). The bent function \(A\) contributes \(sx\) up to
affine terms. Both \(B_0\) and \(B_1\) have the term \(yz\). Hence the
coefficient of \(yz\) in \(B\) is one and that of \(syz\) is zero.
Write the last gate of \(B\) as
\[
  B=c_0+c_1 q+c_2 z+c_3 qz,\qquad c_i\in\F .
\]
The term \(yz\) forces \(c_3=1\) and a nonzero coefficient of \(y\)
in \(q\). The absence of \(syz\) excludes a term \(sy\) in \(q\).
Since \(q\) depends on both inputs, \(q=s+y+c\) for a bit \(c\).
The three quadratic terms in \(f\) are therefore \(xs,sz,yz\).
This is the path \(x,s,z,y\), completing the induction.

\step{Realising both forms.}
For a perfect matching use \(n/2\) product gates and \(n/2-1\) XOR
gates. The path \(a,b,c,d\) is computed in four gates by the identity
\[
 ab+bc+cd=b(a+c)+cd.
\]
Each additional isolated edge costs two gates, one for its product
and one to add it. This gives \(n\) gates in total for the second form.

For clarity, the standard quadratic graph criterion
\cite{rothaus,bck} also explains why every affine term is free here.
For a homogeneous quadratic \(Q\) with adjacency matrix \(M\), we have
\(Q(x+t)+Q(x)=x^{\mathsf T}Mt+Q(t)\).
If \(M\) is nonsingular, each nonzero displacement gives a balanced
derivative, so \(Q\) is bent. If \(M\) is singular, a nonzero kernel
vector gives a constant derivative. Each edge and \(P_4\) have
nonsingular adjacency matrices over \(\F\). For the path, the endpoint
equations in \(Mt=0\) first force the interior entries to vanish, then
the other two equations force the endpoints to vanish. The block sum
is therefore nonsingular.

For any desired linear coefficient vector \(v\), choose \(t\) with \(Mt=v\).
Complementing the indicated inputs computes \(Q(x+t)\) at the same
cost, and output complementation adjusts the constant. The lower bound
\(n-1\) is sharp for a matching. Necessity excludes that size for a path
with matching edges. This proves Theorem~\ref{main}. \hfill\(\square\)

\begin{corollary}\label{count}
For even \(n\ge2\) the number of labelled bent functions with
\(\cc(f)\le n\) is
\[
 2^{n+1}(n-1)!!\left(1+\frac{n(n-2)}{2}\right).
\]
\end{corollary}
\begin{proof}
There are \((n-1)!!\) perfect matchings. For \(n\ge4\), choose four
vertices, order them up to reversal and match the others. This gives
\(12\binom n4(n-5)!!\) further graphs, with \((-1)!!=1\). For \(n=2\)
there are no paths. The unique multilinear representation distinguishes
the \(2^{n+1}\) affine choices on each graph and separates different graphs.
\end{proof}

\heading{5\quad A family with identical spectral magnitudes}
Let \(m\ge1\) and \(F_h(x,y)=x\cdot y+h(y)\), where \(x,y\in\F^m\) and
\(h\) is any Boolean function. This is the identity-permutation case of
the Maiorana--McFarland construction~\cite{carlet,roetteler}. Summing
first over \(x\) leaves only \(y=a\), giving
\[
 \W_{F_h}(a,b)=2^m(-1)^{h(a)+a\cdot b}.
\]
Thus every \(F_h\) is bent.

\newpage
\step{Gate counts and coordinate faces.}
Every \(x_i\) is paired with \(y_i\) in the quadratic part. By
Theorem~\ref{main}, \(\cc(F_h)=2m-1\) if \(h\) is affine and
\(\cc(F_h)=2m\) if \(h\) is an affine function plus exactly one product
\(y_i y_j\) with \(i\ne j\). In every other case \(\cc(F_h)>2m\).
Indeed, two or more additional edges or any term of higher degree
violate the classification.

For \(m\ge3\), take \(h=0\) and \(h=y_1\cdots y_m\). The functions have
different answers to the gate-bound question and identical Walsh
magnitudes. They also have equal Hamming weight on every coordinate
face leaving at least one \(x_i\) free. They differ only where
\(y=\mathbf 1\). On that slice, flipping a free \(x_i\) pairs zeros and
ones in either function. Among all \(3^{2m}\) labelled faces, with each
coordinate fixed to zero, fixed to one or free, the indicated fraction
is \(1-(2/3)^m\).

\heading{6\quad Related work and finite checks}
The graph criterion for quadratics~\cite{bck} tests bentness. Our
question asks which bent functions have small circuits in the given
coordinates. An invertible linear substitution can alter the gate
count. For instance, replacing \(a\) by \(a+c\) in \(ab+cd\) produces
the four-vertex path polynomial.

Zubkov~\cite{zubkov} studies general read-once functions. Disjoint
support decomposition is treated by Plaza and Bertacco~\cite{plaza}.
Carmosino, Dang and Jackman~\cite{cdj} study optimal parity circuits
over the De Morgan basis. In our basis XOR is a single counted gate.
This also differs from multiplicative complexity, where XOR is free
\cite{bf}.

\step{Finite checks independent of the proof.}
For each \(n\) below, we enumerated circuits with \(n-1\) and \(n\)
gates in topological order. At each step we chose an unordered pair of
distinct signals, allowing zero, one or two new inputs, numbered at
first use. All earlier signals remained available for reuse. We kept
only wirings in which every input and gate reaches the last gate.
Up to output complement the essential tables are
\(uv,\ u\lor v,\ u+v,\ u(1+v),\ (1+u)v\). Complements on internal wires
are absorbed into the consuming tables. We tested the Walsh magnitudes,
restored all input permutations and output complements, and retained
the least cost of each distinct truth table.

\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Inputs \(n\) & Minimum \(n-1\) gates & Minimum \(n\) gates & Total at most \(n\)\\
\midrule
2 & 8 & 0 & 8\\
4 & 96 & 384 & 480\\
6 & 1,920 & 23,040 & 24,960\\
\bottomrule
\end{tabular}
\end{center}
For six inputs the two budgets gave 16 and 1,038 wiring sequences,
hence \(16\cdot 5^5+1{,}038\cdot 5^6=16{,}268{,}750\) gate assignments.
We checked the polynomial of every qualifying truth table against
the graph type predicted by its minimum cost. A separate four-input computation built sets
of available truth tables by gate count and confirmed the same 480
functions among all 896 bent functions. The general proof uses neither
enumeration.

\step{AI assistance.}
OpenAI's ChatGPT and Codex assisted with proof exploration, drafting,
literature searches and computational checks.

\newpage
\begingroup
\renewcommand{\refname}{\large\color{ink}References}

\endgroup


\begin{thebibliography}{9}
\setlength{\itemsep}{7pt}
\bibitem{bck}
A.~Bhrushundi, S.~Chakraborty and R.~Kulkarni.
Property testing bounds for linear and quadratic functions via parity
decision trees. In \emph{Computer Science -- Theory and Applications},
LNCS 8476, 97--110, 2014.
\href{https://doi.org/10.1007/978-3-319-06686-8_8}{\textsf{doi:\,10.1007/978-3-319-06686-8\_8}}.

\bibitem{bf}
J.~Boyar and M.~G.~Find.
Multiplicative complexity of vector valued Boolean functions.
\emph{Theoretical Computer Science} 720 (2018), 36--46.
\doi{10.1016/j.tcs.2018.02.023}.

\bibitem{carlet}
C.~Carlet. \emph{Boolean Functions for Cryptography and Coding Theory}.
Cambridge University Press, 2021, Chapter~6.
\doi{10.1017/9781108606806}.

\bibitem{cdj}
M.~Carmosino, N.~Dang and T.~Jackman.
Simple circuit extensions for XOR in PTIME.
In \emph{43rd International Symposium on Theoretical Aspects of
Computer Science}, LIPIcs 364, Article~23, 2026.
\doi{10.4230/LIPIcs.STACS.2026.23}.

\bibitem{plaza}
S.~Plaza and V.~Bertacco.
STACCATO: Disjoint support decompositions from BDDs through symbolic
kernels. In \emph{Asia and South Pacific Design Automation Conference},
276--279, 2005.
\doi{10.1145/1120725.1120848}.

\bibitem{roetteler}
M.~R\"otteler. Quantum algorithms for highly non-linear Boolean functions.
In \emph{Proceedings of the Twenty-First Annual ACM--SIAM Symposium
on Discrete Algorithms}, 448--457, 2010.
\doi{10.1137/1.9781611973075.37}.

\bibitem{rothaus}
O.~S.~Rothaus. On \textquotedblleft bent\textquotedblright{} functions.
\emph{Journal of Combinatorial Theory, Series A} 20 (1976), 300--305.
\doi{10.1016/0097-3165(76)90024-8}.

\bibitem{zubkov}
O.~V.~Zubkov.
On the number of repetition-free Boolean functions in the basis
\(\{\mathbin{\&},\vee,\oplus,-\}\) (in Russian).
\emph{Diskretnyi Analiz i Issledovanie Operatsii, Series 1}
10(1) (2003), 41--60.
\href{https://www.mathnet.ru/rus/da152}{\textsf{Math-Net.Ru: da152}}.
\end{thebibliography}
\end{document}